\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdftitle={Central hyperplane sections of Hanner polytopes and Kalai's 3\string^d conjecture},
  pdfauthor={Peiwei Wu and Qian Peng},
  pdfsubject={Face counts for sections and projections of Hanner polytopes},
  pdfkeywords={combinatorial convexity, centrally symmetric polytopes, Hanner polytopes, hyperplane sections, face numbers, sections and projections}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cFo}{\mathcal{F}^{\circ}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cN}{\mathcal{N}}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\relint}{relint}
\newcommand{\jn}[2]{[#1,#2]}

\newtheorem{example}[theorem]{Example}
\newcommand{\card}[1]{\lvert#1\rvert}
\begin{document}

\title[Hyperplane sections of Hanner polytopes]{Central hyperplane sections of\\
Hanner polytopes and Kalai's $3^d$ conjecture}

\author[Peiwei Wu]{Peiwei Wu}
\author[Qian Peng]{Qian Peng}
\thanks{Peiwei Wu and Qian Peng, The University of Melbourne.
Corresponding author: Qian~Peng.}

\date{30 November 2026}

\subjclass[2020]{Primary 52B05; Secondary 52B12}
\keywords{Hanner polytopes, central hyperplane sections, face numbers,
centrally symmetric polytopes, Kalai's conjecture}

\begin{abstract}
Every central hyperplane section of a $d$-dimensional Hanner polytope has
at least $3^{d-1}$ nonempty faces, including the section itself. The same
bound holds for projections along a line. We group the faces of the
original polytope into triples with cyclically matched extreme heights.
The grouping passes to both products and free sums and also gives
criteria for equality in terms of the cutting functional.
\end{abstract}

\maketitle

\section{Introduction}

Let $s(P)$ denote the number of nonempty faces of a polytope $P$, including
$P$ itself. Kalai~\cite{Kalai89} conjectured that $s(P)\ge 3^d$ for every
centrally symmetric $d$-polytope $P$. The Hanner polytopes
\cite{Hanner56} attain equality. They are obtained from $[-1,1]$ by
iterating products and free sums, with invertible linear changes of
coordinates allowed. For polytopes in complementary coordinate spaces,
the free sum is
\[
  K_1\oplus K_2=\conv\bigl(K_1\times\{0\}\ \cup\ \{0\}\times K_2\bigr).
\]

The conjecture holds in dimensions at most four~\cite{SWZ09}, for simple
and simplicial polytopes~\cite{Stanley87}, and for several families
defined by symmetry or a choice of coordinates
\cite{FHSZ13,CP26,SW25}. For a section of a cube, Stanley's theorem
applies if the cutting hyperplane avoids the vertices. Kitamura's
cube-section lemma~\cite[Lemma~4.1]{Kitamura26} includes cuts through
vertices, by a cyclic permutation of the three face states in each
coordinate. To extend this argument to Hanner polytopes, the grouping
has to pass through both products and free sums.

\begin{theorem}\label{thm:main}
Let $K$ be a Hanner polytope of dimension $d\ge 1$ and let $c$ be a nonzero linear functional on its span.
Then the centrally symmetric $(d-1)$-polytope $K\cap\ker c$ satisfies
\[
  s(K\cap\ker c)\ \ge\ 3^{d-1}.
\]
\end{theorem}

\begin{corollary}\label{cor:proj}
Let $K$ be a Hanner polytope of dimension $d$ and $\pi$ a linear map defined on its $d$-dimensional span
whose kernel is one-dimensional. Then $s(\pi(K))\ge 3^{d-1}$.
\end{corollary}

The bound is attained by a coordinate section of a cube. For
cross-polytopes the section bound also follows by polarity from the
zonotope case~\cite[Remark~5]{SW25}. Karasev~\cite{Karasev19} proved
Mahler's volume-product inequality for the same family of sections and
projections, and Winter~\cite{Winter26} relates the volume product to the
number of maximal flags. Here the count is of individual faces.
A central cut can lose the coordinate structure of the parent. The
example in Section~\ref{sec:remarks} gives a mixed Hanner section whose
linear images are all outside the locally anti-blocking class.

A face of the section comes from a unique face $F$ of $K$ whose relative
interior meets the cutting hyperplane. We count the faces on one side
of the cut, using the minimum $m(F)$ and maximum $M(F)$ of the cutting
functional on $F$. In a triple with
$m(F_j)=-M(F_{j+1})$ for $j$ modulo three, at most one face lies in the
positive closed half-space and extends outside the hyperplane. Central
symmetry gives the same count on the negative side. Consequently at
least a third of the faces of $K$ contribute to the section. The
construction combines triples by adding heights in a product. For free
sums we also need to account for faces with an empty component. The triple
containing each whole factor supplies the two constant-height faces
used in this step.

Equality requires exactly one positive-side face in every triple.
For products we turn that condition into a test using the two tables
of face heights. This also describes the effect of rescaling one
restriction and gives explicit equality cases for two cross-polytopes.
For free sums with two nonzero restrictions, equality holds precisely
when each factor has just one antipodal pair of vertices outside the
restricted kernel. The free-sum and prism results first appeared in
\cite{PriorVersion}. The product criterion and its refinements appear
in the second archive release~\cite{CurrentArchive}.

\section{Faces, sections and ranges}\label{sec:prelim}

All polytopes are convex and live in finite-dimensional real vector spaces. A \emph{face} of a
polytope $P$ is $P$ itself or the set where a linear functional attains its maximum over $P$; we
only consider nonempty faces, and a face is \emph{proper} if it is not $P$. The relative interiors
of the nonempty faces of $P$ partition $P$.

For a polytope $P$ and a functional $c$, set $H=\ker c$. The following supporting
multiplier gives a proof of the section correspondence that covers hyperplanes through vertices.

\begin{lemma}\label{lem:lift}
Let $P=\conv V$ for a finite nonempty set $V$. If $L$ attains its maximum $t$ on
$P\cap H$, there is a real $k$ such that $L-kc\le t$ on $P$. Its contact face
$F=\{x\in P:(L-kc)(x)=t\}$ lies in $H$ or contains points on both sides of $H$.
In both cases $F\cap H$ is the maximizer set of $L$ in $P\cap H$.
\end{lemma}
\begin{proof}
For $v\in V$ with $c(v)\ne0$ put $q_v=(L(v)-t)/c(v)$. We need
$k\ge q_v$ for $c(v)>0$ and $k\le q_v$ for $c(v)<0$. Each lower constraint is at most
each upper constraint: if $c(v)>0>c(w)$, the point
\[
    \frac{-c(w)v+c(v)w}{c(v)-c(w)}\in P\cap H
\]
has $L$-value at most $t$, which gives $q_v\le q_w$. At zero-height generators the required
inequality already holds. Hence the feasible $k$ form a nonempty interval, possibly unbounded.
Every feasible inequality extends from $V$ to $P$ by convexity.

If the interval has positive length, take three feasible values $k_-< k <k_+$.
At a point of contact for $k$, comparison with $k_-$ and $k_+$ forces $c=0$.
Thus $F\subset H$. If the interval is a singleton, finiteness yields a positive-height and
a negative-height generator attaining its endpoints. Both lie in $F$, so $F$ contains points on opposite sides.
In both cases a maximizer in $P\cap H$ lies in $F$. Restricting $L-kc$ back to $H$
gives the stated contact set.
\end{proof}

\begin{lemma}\label{lem:section}
Let $P$ be a polytope and $H$ a linear hyperplane. The map $F\mapsto F\cap H$ is a bijection from
the set of faces $F\in\cF(P)$ with $\relint F\cap H\neq\emptyset$ onto $\cF(P\cap H)$.
\end{lemma}

\begin{proof}
Let $F$ have a relative interior point in $H$. A supporting functional for
$F$ therefore restricts to one exposing $F\cap H$ in the section, with the zero functional
permitted for the whole polytope. If two such faces $F,G$ have the same intersection with $H$,
a relative interior point of $F$ lies in $G$. Every supporting functional exposing $G$
is then constant on $F$, so $F\subseteq G$. Interchanging $F,G$ gives equality.
For surjectivity, extend an exposing functional on $H$ to the ambient finite-dimensional space
and apply Lemma~\ref{lem:lift}. Its contact face has relative interior meeting $H$: this is
immediate if it lies in $H$, and otherwise its relative interior takes all values strictly
between its extreme heights. All faces of a polytope are exposed.
\end{proof}

Take the octahedron $P=\conv\{\pm e_1,\pm e_2,\pm e_3\}$ in
Figure~\ref{fig:octahedron-section}. The hyperplane avoids its vertices
and crosses the six edges $[e_i,-e_j]$, $i\ne j$, at their midpoints
$(e_i-e_j)/2$. These are the vertices of the section. The six triangular
facets with vertices on both sides give the sides of the hexagon, and the
octahedron itself gives the whole hexagon. When a hyperplane passes through
vertices, faces contained in the hyperplane can also contribute.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\footnotesize, line join=round, line cap=round]
  \coordinate (P1) at ( 1.132, 0.715);
  \coordinate (P2) at ( 0.453, 1.598);
  \coordinate (P3) at (-1.585, 0.967);
  \coordinate (M1) at (-1.132,-0.715);
  \coordinate (M2) at (-0.453,-1.598);
  \coordinate (M3) at ( 1.585,-0.967);
  \foreach \i/\j [count=\k] in {1/2,1/3,2/3,2/1,3/1,3/2}
    \path (P\i) -- coordinate[midway] (S\k) (M\j);
  \fill[orange!18] (P1)--(M2)--(M3)--cycle;
  \fill[blue!12,opacity=.7] (S1)--(S2)--(S3)--(S4)--(S5)--(S6)--cycle;
  \foreach \from/\to in {M1/P2,M1/M3,P2/M3}
    \draw[black!55, densely dashed] (\from)--(\to);
  \foreach \from/\to in {M1/M2,P1/M2,P1/P2,M1/P3,P1/M3,P1/P3,
                             M2/M3,M2/P3,P2/P3}
    \draw[black!75] (\from)--(\to);
  \draw[blue!55!black,semithick] (S1)--(S2)--(S3)--(S4)--(S5)--(S6)--cycle;
  \draw[orange!75!black,very thick] (S1)--(S2);
  \foreach \k in {1,...,6} \fill[blue!55!black] (S\k) circle[radius=1.25pt];
  \node[above right,inner sep=1.5pt] at (P1) {$e_1$};
  \node[below left,inner sep=1.5pt] at (M2) {$-e_2$};
  \node[below right,inner sep=1.5pt] at (M3) {$-e_3$};
  \node[below right,inner sep=1.5pt] at (S1) {$p$};

  \begin{scope}[xshift=5cm]
    \foreach \k/\theta in {1/330,2/30,3/90,4/150,5/210,6/270}
      \coordinate (R\k) at (\theta:1.28);
    \fill[blue!12] (R1)--(R2)--(R3)--(R4)--(R5)--(R6)--cycle;
    \draw[blue!55!black,semithick] (R1)--(R2)--(R3)--(R4)--(R5)--(R6)--cycle;
    \draw[orange!75!black,very thick] (R1)--(R2);
    \foreach \k in {1,...,6} \fill[blue!55!black] (R\k) circle[radius=1.25pt];
    \node[below right,inner sep=1.5pt] at (R1) {$p$};
  \end{scope}
\end{tikzpicture}
\caption{The central section given by $x_1+x_2+x_3=0$.
The marked vertex is $p=(e_1-e_2)/2$. The shaded facet with
vertices $e_1$, $-e_2$ and $-e_3$ contributes the highlighted side.}
\label{fig:octahedron-section}
\end{figure}

Let $K$ be a centrally symmetric polytope with the origin in its interior and let $c$ be a linear
functional. For $F\in\cF(K)$ put
\[
  m(F)=\min_{x\in F}c(x),\qquad M(F)=\max_{x\in F}c(x),\qquad W=M(K)=-m(K).
\]
The set $-F$ is again a face and
\begin{equation}\label{eq:neg}
  m(-F)=-M(F),\qquad M(-F)=-m(F),\qquad -W\le m(F)\le M(F)\le W .
\end{equation}
Let
\[
  \cP=\{F\in\cF(K): m(F)\ge 0\text{ and }M(F)>0\},\qquad p(K,c)=|\cP|.
\]
These are the faces contained in the closed half-space $\{c\ge 0\}$ and not in $\ker c$.

\begin{lemma}\label{lem:hemisphere}
With the above notation, $s(K\cap\ker c)=s(K)-2\,p(K,c)$.
\end{lemma}

\begin{proof}
The image of $\relint F$ under $c$ is the open interval $(m(F),M(F))$ if $m(F)<M(F)$ and the point
$m(F)$ otherwise. Hence $\ker c$ meets $\relint F$ if and only if $m(F)<0<M(F)$ or
$m(F)=M(F)=0$. Every other face belongs to $\cP$ or to
$\cN=\{F: M(F)\le 0\text{ and }m(F)<0\}$, and by \eqref{eq:neg} the map $F\mapsto -F$ is a bijection
from $\cP$ onto $\cN$. The claim follows from Lemma~\ref{lem:section}.
\end{proof}

\subsection*{Products and free sums}
Let $K_1,K_2$ be centrally symmetric polytopes with the origin in their interiors, and let
$c=c_1\oplus c_2$ be a functional on the product of their ambient spaces, $c(x,y)=c_1(x)+c_2(y)$.
We write $m_i,M_i,W_i$ for the quantities defined by $c_i$ on $K_i$.

\emph{Products.} The nonempty faces of $K_1\times K_2$ are the products $F_1\times F_2$ with
$F_i\in\cF(K_i)$, and
\begin{equation}\label{eq:prod}
  m(F_1\times F_2)=m_1(F_1)+m_2(F_2),\qquad M(F_1\times F_2)=M_1(F_1)+M_2(F_2).
\end{equation}

\emph{Free sums.} Let $\cFo(K_i)$ consist of the proper faces of $K_i$ and the empty set. For
$A\in\cFo(K_1)$ and $B\in\cFo(K_2)$, not both empty, put
\[
  \jn{A}{B}=\conv\bigl(A\times\{0\}\ \cup\ \{0\}\times B\bigr).
\]
The nonempty faces of $K=K_1\oplus K_2$ are $K$ itself and the sets $\jn{A}{B}$, and different
pairs give different faces; this follows by polarity from the description of the faces of a
product, since $(K_1\oplus K_2)^{\circ}=K_1^{\circ}\times K_2^{\circ}$ (see for instance
\cite{Ziegler95}). A linear functional attains its extreme values on a convex hull on the
generating set, so
\begin{equation}\label{eq:sum}
  m\jn{A}{B}=\min\{m_1(A),m_2(B)\},\qquad M\jn{A}{B}=\max\{M_1(A),M_2(B)\},
\end{equation}
where an empty face is omitted, and $W=\max\{W_1,W_2\}$.

A Hanner polytope of dimension $d$ has $3^d$ nonempty faces, as one sees by induction from these
descriptions.

\section{Triangle decompositions}\label{sec:td}

The range of the cutting functional on each face tells us whether that
face contributes to the section. We group the ranges in threes so that
if one face stays on the positive side, neither of the other two can
be counted there.
For the induction we also keep track of the triple containing the
whole polytope. Its two other faces will supply the extreme levels
in the free-sum construction.

\begin{definition}\label{def:td}
Let $K$ be a centrally symmetric polytope with the origin in its interior and $c$ a linear
functional. A \emph{triangle decomposition} of $(K,c)$ is a partition of $\cF(K)$ into ordered
triples $(F_0,F_1,F_2)$ of pairwise distinct faces, considered up to cyclic rotation, such that
\begin{equation}\label{eq:td}
  m(F_j)=-M(F_{j+1})\qquad\text{for all } j\in\mathbb{Z}/3 .
\end{equation}
It is \emph{normalised} if the triple containing $K$ is $(K,G,G')$ with $c\equiv W$ on $G$ and
$c\equiv -W$ on $G'$.
\end{definition}

Think of a face $F$ as an arrow from $-M(F)$ to $m(F)$ on the real line.
The matching in \eqref{eq:td} joins three such arrows into a closed walk.

\begin{lemma}\label{lem:count}
If $(K,c)$ has a triangle decomposition, then $p(K,c)\le s(K)/3$. Consequently, if $c\ne 0$, then
$s(K\cap\ker c)\ge s(K)/3$.
\end{lemma}

\begin{proof}
Let $(F_0,F_1,F_2)$ be a triple and suppose $F_0\in\cP$, that is $m(F_0)\ge 0$ and $M(F_0)>0$.
Then $M(F_1)=-m(F_0)\le 0$, so $F_1\notin\cP$, and $m(F_2)=-M(F_0)<0$, so $F_2\notin\cP$. Thus
every triple contains at most one face of $\cP$, and the number of triples is $s(K)/3$. The second
statement follows from Lemma~\ref{lem:hemisphere}.
\end{proof}

\begin{lemma}[Segment]\label{lem:segment}
Let $K=[-1,1]$ and $c(x)=wx$ with $w\ge 0$. Then $(K,\{1\},\{-1\})$ is a normalised triangle
decomposition.
\end{lemma}

\begin{proof}
We have $m(K)=-w=-M(\{1\})$, $m(\{1\})=w=-M(\{-1\})$ and $m(\{-1\})=-w=-M(K)$, and $W=w$.
\end{proof}

\begin{lemma}[Products]\label{lem:product}
If $(K_1,c_1)$ and $(K_2,c_2)$ have normalised triangle decompositions, then so does
$(K_1\times K_2,\ c_1\oplus c_2)$.
\end{lemma}

\begin{proof}
For a triple $(A_0,A_1,A_2)$ of $K_1$, a triple $(B_0,B_1,B_2)$ of $K_2$ and $s\in\mathbb{Z}/3$
consider
\[
  \bigl(A_0\times B_{s},\ A_1\times B_{1+s},\ A_2\times B_{2+s}\bigr).
\]
By \eqref{eq:prod}, $m(A_j\times B_{j+s})=-M_1(A_{j+1})-M_2(B_{j+1+s})=-M(A_{j+1}\times B_{j+1+s})$.
For fixed triples the three values of $s$ give a partition of the nine products
$A_i\times B_j$, so we obtain a partition of $\cF(K_1\times K_2)$. If $(K_i,G_i,G_i')$ are the
special triples, then $s=0$ gives $(K_1\times K_2,\ G_1\times G_2,\ G_1'\times G_2')$, and $c$ is
constantly $W_1+W_2=W$ on $G_1\times G_2$ and $-W$ on $G_1'\times G_2'$.
\end{proof}

For the free sum, the cyclic matching still works for joins of
faces from two triples that each avoid the whole factor. Joins with an empty
component require a separate grouping. We order the factors by their
maximum heights and use the outer levels of the larger factor first.
Only the joins of a triple of that factor with the three labels
$\emptyset,G_1,G_1'$ from the smaller factor then remain. Here $G_1,G_1'$
are its two constant-height faces from the normalised triple.

\begin{lemma}[Free sums]\label{lem:sum}
If $(K_1,c_1)$ and $(K_2,c_2)$ have normalised triangle decompositions, then so does
$(K_1\oplus K_2,\ c_1\oplus c_2)$.
\end{lemma}

\begin{proof}
Exchanging the two factors if necessary we may assume $W_1\le W_2$, so that $W=W_2$. Let
$(K_i,G_i,G_i')$ be the special triples; we call the other triples \emph{ordinary}. All faces in
ordinary triples are proper, and so are $G_i,G_i'$. We list triples of faces of $K=K_1\oplus K_2$
and check \eqref{eq:td} with the help of \eqref{eq:neg} and \eqref{eq:sum}.

\smallskip\noindent\textbf{(a)} The triple $\bigl(K,\ \jn{\emptyset}{G_2},\ \jn{\emptyset}{G_2'}\bigr)$.
Here $m(K)=-W_2=-M_2(G_2)$, $m\jn{\emptyset}{G_2}=W_2=-M_2(G_2')$ and
$m\jn{\emptyset}{G_2'}=-W_2=-M(K)$. This is the triple containing $K$, and $c$ is constantly
$W$ on $\jn{\emptyset}{G_2}$ and $-W$ on $\jn{\emptyset}{G_2'}$, as required for a normalised
decomposition.

\smallskip\noindent\textbf{(b)} For every proper face $B$ of $K_1$ the triple
\[
  \bigl(\jn{-B}{G_2},\ \jn{B}{\emptyset},\ \jn{-B}{G_2'}\bigr).
\]
Since $m_1(-B)\le W_1\le W_2$ we get $m\jn{-B}{G_2}=m_1(-B)=-M_1(B)=-M\jn{B}{\emptyset}$.
Since $M_1(-B)\ge -W_1\ge -W_2$ we get $M\jn{-B}{G_2'}=M_1(-B)=-m_1(B)=-m\jn{B}{\emptyset}$.
Finally $m\jn{-B}{G_2'}=-W_2=-M\jn{-B}{G_2}$.

\smallskip\noindent\textbf{(c)} For every ordinary triple $(A_0,A_1,A_2)$ of $K_1$, every ordinary
triple $(B_0,B_1,B_2)$ of $K_2$ and every $s\in\mathbb{Z}/3$ the triple with members
$\jn{A_j}{B_{j+s}}$, $j\in\mathbb{Z}/3$. Indeed
\[
  m\jn{A_j}{B_{j+s}}=\min\{-M_1(A_{j+1}),-M_2(B_{j+1+s})\}=-M\jn{A_{j+1}}{B_{j+1+s}} .
\]

\smallskip\noindent\textbf{(d)} Let $(B_0,B_1,B_2)$ be an ordinary triple of $K_2$. It remains to
arrange the nine faces $\jn{\emptyset}{B_j}$, $\jn{G_1}{B_j}$, $\jn{G_1'}{B_j}$. Put
$q_j=-M_2(B_j)$, so that $m_2(B_j)=q_{j+1}$ and, because $m_2(B_j)\le M_2(B_j)$,
\begin{equation}\label{eq:q}
  q_j+q_{j+1}\le 0\qquad (j\in\mathbb{Z}/3).
\end{equation}
By \eqref{eq:sum},
\begin{align*}
  m\jn{G_1}{B_j}&=\min\{W_1,q_{j+1}\}, & M\jn{G_1}{B_j}&=\max\{W_1,-q_j\},\\
  m\jn{G_1'}{B_j}&=\min\{-W_1,q_{j+1}\}, & M\jn{G_1'}{B_j}&=\max\{-W_1,-q_j\},
\end{align*}
and $m\jn{\emptyset}{B_j}=q_{j+1}$, $M\jn{\emptyset}{B_j}=-q_j$.

\emph{Case 1: $q_j\le W_1$ for all $j$.} We take the three triples
\[
  \bigl(\jn{\emptyset}{B_j},\ \jn{G_1'}{B_{j+1}},\ \jn{G_1}{B_{j+2}}\bigr),\qquad j\in\mathbb{Z}/3 .
\]
The three equalities required by \eqref{eq:td} read
\begin{gather*}
  q_{j+1}=\min\{W_1,q_{j+1}\},\qquad \min\{W_1,q_{j}\}=q_j ,\\
  \min\{-W_1,q_{j+2}\}=-\max\{W_1,-q_{j+2}\} ;
\end{gather*}
the two in the first line hold by the assumption of this case and the last one is an identity.

\emph{Case 2: $q_k>W_1$ for some $k$.} After a cyclic relabelling, $k=0$. By \eqref{eq:q},
$q_1\le -q_0<-W_1$ and $q_2\le -q_0<-W_1$. We take the triples
\begin{gather*}
  \bigl(\jn{\emptyset}{B_0},\jn{\emptyset}{B_1},\jn{\emptyset}{B_2}\bigr),\\
  \bigl(\jn{G_1}{B_1},\jn{G_1}{B_2},\jn{G_1'}{B_0}\bigr),\qquad
  \bigl(\jn{G_1'}{B_1},\jn{G_1'}{B_2},\jn{G_1}{B_0}\bigr).
\end{gather*}
The first one satisfies \eqref{eq:td} because $(B_0,B_1,B_2)$ does. In the second one the values
of $m$ are $q_2,\ W_1,\ q_1$ and the values of $M$ are $-q_1,\ -q_2,\ -W_1$; in the third one the
values of $m$ are $q_2,\ -W_1,\ q_1$ and the values of $M$ are $-q_1,\ -q_2,\ W_1$. In both cases
\eqref{eq:td} holds.

\smallskip
It remains to see that every face of $K$ occurs in exactly one of the listed triples. The face $K$
and the joins $\jn{A}{B}$ with $B\in\{\emptyset,G_2,G_2'\}$ occur in (a) if $A=\emptyset$ and in (b)
otherwise, because $B\mapsto -B$ is a bijection of the proper faces of $K_1$. A join $\jn{A}{B}$
in which $B$ belongs to an ordinary triple occurs in (d) if $A\in\{\emptyset,G_1,G_1'\}$ and in (c)
otherwise, and in (c) every pair $(A_i,B_j)$ appears for exactly one value of $s$. The faces in
each triple are pairwise distinct.
\end{proof}

\begin{theorem}\label{thm:td}
For every Hanner polytope $K$ and every linear functional $c$, the pair $(K,c)$ has a normalised
triangle decomposition.
\end{theorem}

\begin{proof}
An invertible linear map carries faces to faces and transports the functional, so we may assume
that $K$ is built from segments $[-1,1]$ by products and free sums. A linear functional on a
product of two spaces is of the form $c_1\oplus c_2$. For a segment with $c(x)=wx$ and $w<0$ we
apply Lemma~\ref{lem:segment} after the symmetry $x\mapsto -x$. The claim follows by induction from
Lemmas~\ref{lem:segment}, \ref{lem:product} and~\ref{lem:sum}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Theorem~\ref{thm:td} and Lemma~\ref{lem:count},
$s(K\cap\ker c)\ge s(K)/3=3^{d}/3$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:proj}]
Let $L=\ker\pi$, a line through the origin, and let $H=L^{\perp}$ be the hyperplane of functionals
vanishing on $L$. The polar of $\pi(K)$ is linearly isomorphic to $K^{\circ}\cap H$, the polar of a
Hanner polytope is a Hanner polytope, and a polytope with the origin in its interior has as many
nonempty faces as its polar. Apply Theorem~\ref{thm:main} to $K^{\circ}$.
\end{proof}

\section{Free sums and cross-polytope prisms}\label{sec:refinements}

The general bound uses a partition into triples. A free sum also gives
a direct count, because a face is a join of at most two proper faces.
When the hyperplane avoids all vertices, a join lies on the positive
side exactly when all its nonempty components do. This extra constraint
often raises the lower bound.

\subsection{Vertex-avoiding sections of a free sum}
\begin{theorem}\label{thm:free-gap}
Let $K=A\oplus B$ be the free sum of two Hanner polytopes with dimensions $a,b\ge1$.
If a central hyperplane $H$ contains no vertex of $K$, then
\[
 s(K\cap H)\ \ge\ 3^{a+b}+2-2(3^{a-1}+1)(3^{b-1}+1).
\]
For each pair $(a,b)$ this bound is attained. It exceeds $3^{a+b-1}$ if $a+b\ge3$.
\end{theorem}

\begin{proof}
Write $H=\ker c$ and denote the positive-side face counts for $K,A,B$ by $p,p_A,p_B$,
using the restrictions of $c$ on the factors. Every vertex of either factor is a vertex of
the free sum. Because $H$ avoids them all, a nonempty face lies on the positive side exactly
when all its vertices have positive $c$-value. Adjoining the empty face in each of the three
counts gives the identity
\[
  1+p=(1+p_A)(1+p_B).
\]
Indeed, every proper face of $A\oplus B$ is the join of a unique pair of proper faces,
allowing an empty member, and the all-empty pair accounts for the added unit. A nonempty
join has all vertices positive exactly when each of its nonempty members has this property.
Lemma~\ref{lem:count} and Theorem~\ref{thm:td} give $p_A\le 3^{a-1}$ and
$p_B\le 3^{b-1}$. Substitution in $s(K\cap H)=3^{a+b}-2p$ gives the bound.

Take $A=[-1,1]^a$, $B=[-1,1]^b$, and $c(x,y)=x_1+y_1$. Every vertex of the free sum
has value $1$ or $-1$. A positive face of either factor fixes its first coordinate at $1$
and leaves three choices of state for each other coordinate. Thus both bounds on $p_A,p_B$
are attained. Writing $u=3^{a-1}$ and $v=3^{b-1}$, the improvement over $3^{a+b-1}$ is
$2[(u-1)v+(v-1)u]$, positive if $a+b\ge3$.
\end{proof}
\subsection{Equality at a free sum}\label{sec:free-equality}
For a nonzero functional $u$ on a $d$-dimensional Hanner polytope $P$, write
$N_P=3^{d-1}$ and let $f_{P,u}(t)$ count the nonempty faces on which $u$ is
constant with value $t$. Write $z_P=f_{P,u}(0)$ and $p_P=p(P,u)$.
When using a zero functional on a factor, let $z_P$ instead denote the number
of \emph{proper} nonempty faces in its kernel, namely $3^d-1$. For an active
(nonzero) functional the two conventions agree.

\begin{lemma}\label{lem:level-rigidity}
For $u\ne0$, one has $f_{P,u}(t)\le N_P$ for every $t$ and $z_P\le N_P-1$.
Equality $z_P=N_P-1$ holds if and only if exactly one antipodal pair of
vertices of $P$ lies outside $\ker u$. In that case $p_P=N_P$.
\end{lemma}

\begin{proof}
We prove the bounds and the necessity of the vertex condition by induction on
a Hanner expression. For a segment and a nonzero functional each endpoint
level contains one face and the zero level contains none. Its two vertices
form the required pair. Write $P$ as a product or free sum of factors $A,B$
of dimensions $r,s\ge1$, with $n_A=3^{r-1}$ and $n_B=3^{s-1}$. Thus
$N_P=3n_A n_B$. Denote the level counts of the two factors by $f_A,f_B$.

In a product, constancy on a product face requires constancy on both factors,
and $f_P(t)=\sum_v f_A(t-v)f_B(v)$, a finite sum over occupied levels of $B$.
Exchange factors so that $A$ is active. Then
$f_P(t)\le n_A\sum_v f_B(v)\le n_A3^s=N_P$.
If $B$ is silent, $z_P=3^s z_A\le3^s(n_A-1)<N_P-1$.
If both are active, the entire face of each factor is nonconstant. This gives
\[
 z_P\le n_A(3^s-1),\qquad z_P\le n_B(3^r-1).
\]
In particular $z_P\le N_P-1$, and equality forces $n_A=n_B=1$. Here $P$
is a square. With both coefficients nonzero, none of its edges is constant,
and its four vertex values are $\pm u_1\pm u_2$. The maximum $z_P=2$ thus
requires $|u_1|=|u_2|$. Exactly two opposite vertices then lie outside the
kernel.

In a free sum with both factors active, the description by pairs of proper
faces, allowing an empty component, gives
$f_P(t)=(1+f_A(t))(1+f_B(t))-1$. Thus
$f_P(t)\le n_A n_B+n_A+n_B\le3n_A n_B$. At the zero level the sharper
bounds in the factors yield $z_P\le n_A n_B-1<N_P-1$.
If $A$ is active and $B$ is silent then
$f_P(t)=f_A(t)$ for $t\ne0$ and
$z_P=(1+z_A)3^s-1\le N_P-1$. Equality requires equality for $A$.
The vertices of a free sum are the vertices of the two factors, and all
vertices of $B$ lie in the kernel. The induction hypothesis now proves necessity.

Conversely, suppose the only vertices outside $\ker u$ are $v,-v$.
For $d=1$ the assertion follows from the segment case. For $d\ge2$, the
remaining vertices span $\ker u$ since together with $v$ they span the ambient
space. Their convex hull $E$ is centrally symmetric, has dimension $d-1$,
and contains the origin. We have $P=E\oplus[-v,v]$ in complementary subspaces
and $P\cap\ker u=E$. The face description gives $s(P)=3s(E)$. Its nonempty
proper faces contained in the kernel are precisely the nonempty proper faces
of $E$. Hence $z_P=s(E)-1=N_P-1$, and the section identity
$s(E)=s(P)-2p_P$ gives $p_P=N_P$.
\end{proof}

\begin{theorem}\label{thm:free-equality}
Suppose $P=A\oplus B$ and its cutting functional is nonzero on both factors.
The central section attains $3^{\dim P-1}$ faces if and only if in
\emph{each} factor exactly one antipodal vertex pair lies outside the restricted
kernel. If the functional vanishes on $B$ and is nonzero on $A$, equality is
equivalent to equality for the central section of $A$.
\end{theorem}

\begin{proof}
This extends the positive-face product identity in Theorem~\ref{thm:free-gap} to arbitrary
ties. Write $r=\dim A$, $s=\dim B$, $n_A=3^{r-1}$, and $n_B=3^{s-1}$.
A positive-side proper free-sum face has a component on the positive side and
its other component is either positive-side, contained in the kernel, or
empty. The whole free sum is nonconstant and straddles the kernel. Therefore
\[
 p_P=p_Ap_B+p_A(z_B+1)+p_B(z_A+1).
\]
If both factors are active, the triangle bound and Lemma~\ref{lem:level-rigidity}
give $p_A,z_A+1\le n_A$ and $p_B,z_B+1\le n_B$. Each summand is at most
$n_A n_B$. The section reaches $3^{\dim P-1}$ if and only if all three summands
equal $n_A n_B$. The first summand forces $p_A=n_A$, $p_B=n_B$, since
$n_A,n_B>0$. The other two now force $z_A+1=n_A$, $z_B+1=n_B$. The lemma gives
the asserted vertex criterion and its converse. If $B$ is silent,
$p_B=0$, $z_B+1=3^s$, and the same count gives $p_P=3^s p_A$.
\end{proof}

In particular, when both restrictions are active, an equality section in
Theorem~\ref{thm:free-equality} is itself a Hanner polytope. To see this, let $E_A,E_B$
be the equators of the two factors. The equality cases in the induction of
Lemma~\ref{lem:level-rigidity} show that each equator is a Hanner polytope,
allowing a point as a zero-dimensional factor: a segment gives a point, a square
gives a diagonal segment, and a free sum with a silent factor gives the free sum
of that factor and the equator of the active one. Now write each factor as the free
sum of its equator and its exceptional vertex segment. The remaining two segments
form a two-dimensional diamond, whose central line section is a segment. Hence the
original section is linearly isomorphic to $E_A\oplus E_B\oplus [-1,1]$.

\subsection{Equality for prisms over cross-polytopes}
\label{sec:prism-rigidity}
The cross-polytope $O_m$ is the convex hull of the signed coordinate vectors in $\R^m$.
Let $I=[-1,1]$.
For $(b,a)\in\R^m\times\R$ nonzero, consider the section
\[
  Q=(O_m\times I)\cap\{(x,t): b\cdot x+at=0\}.
\]
By reflecting the last coordinate we may assume $a\ge0$.

\begin{theorem}\label{thm:prism-rigidity}
Let $m\ge3$. If $a>0$, then $s(Q)=3^m$ precisely when
$\max_i |b_i|\le a$. In that case $Q$ is linearly isomorphic to $O_m$.
If $a=0$, then $s(Q)=3^m$ precisely when $b$ has one or two nonzero entries.
\end{theorem}

\begin{proof}
Reflecting individual coordinates, assume $b_i\ge0$. First let $a>0$.
Put $h=\#\{i:b_i>a\}$, $e=\#\{i:b_i=a\}$, and
$l=\#\{i:b_i<a\}$. If $h=0$, then $|b\cdot x|\le a$ on $O_m$, by
evaluation at the vertices. The map $x\mapsto (x,-b\cdot x/a)$ is a linear
isomorphism from $O_m$ onto $Q$.

For $h>0$, each nonempty proper face $F$ of $O_m$ consists of the convex
hull of a nonempty selection of signed vertices, with at most one sign per index.
The whole $O_m$ has extreme values $\pm\max b_i$, so none of the three faces
$O_m\times\{1\}, O_m\times\{-1\}, O_m\times I$ lies on the positive side.
For $F\times\{1\}$ to lie on the positive side, all selected vertices must have
value at least $-a$ under $b$ and at least one must have value greater than $-a$.
There are $2^h3^{e+l}-2^e$ such selections. The subtracted selections consist
of vertices at level $-a$ and include the empty selection.
For $F\times\{-1\}$ the threshold is $a$ with at least one selected value
strictly greater than $a$, giving $2^{h+e}-2^e$ selections. For $F\times I$
the same lower threshold applies, but a nonempty selection at level $a$ already
has strictly positive maximum on $F\times I$, giving $2^{h+e}-1$ selections.
The section count therefore gives
\[
 \frac{s(Q)-3^m}{2}=(3^h-2^h)3^{e+l}-2(2^h-1)2^e+1.                 \tag{*}
\]
Here and in the counts above the empty selection is used only as a counting device.

For $h\ge3$, the inequality $3^h\ge3\cdot2^h$ follows by induction
starting at $h=3$. Since $3^{e+l}\ge2^e$, the right-hand side of (*) is positive.
For $h=2$ it is $5\cdot3^{e+l}-6\cdot2^e+1$. If $l\ge1$ use
$3^{e+l}\ge3\cdot2^e$. If $l=0$ then $e\ge1$ and
$2\cdot3^e\ge3\cdot2^e$.
For $h=1$ it is $3^{e+l}-2\cdot2^e+1$. If $l\ge1$ use the same bound,
and if $l=0$ then $e\ge2$ and $3^e\ge2\cdot2^e$. This proves strictness
in every remaining case, including ties.

If $a=0$, let $k=\#\{i:b_i>0\}\ge1$. In $O_m$ a positive-side face is a
signed selection with all values nonnegative and at least one positive value.
There are $(2^k-1)3^{m-k}$ such faces. Since $Q=(O_m\cap\ker b)\times I$,
the product face count gives
\[
 \frac{s(Q)-3^m}{2}=3^{m-k}(3^k-3\cdot2^k+3).
\]
The factor in parentheses vanishes for $k=1,2$ and is positive for $k\ge3$
by $3^k\ge3\cdot2^k$.
\end{proof}

The vertical equality criterion can also be recovered from the equality case for zonotopes
\cite[Remark~5]{SW25}. The polar of $O_m\cap\ker b$ is the image of the cube under projection
along $b$, generated by the projected coordinate segments. If $b$ has one nonzero entry,
one segment projects to zero. If $b$ has two, two segments become parallel. In each case
the surviving directions form a basis after removing repetitions. With at least three
nonzero entries all $m$ projected coordinate vectors are nonzero and pairwise nonparallel,
so the $(m-1)$-dimensional zonotope is not a parallelepiped. Each distinct generator
direction is an edge direction, as a functional vanishing on that direction alone exposes
such an edge. The exact vertical count used below also follows from the preceding enumeration.

For $a>0$, the section above is the intersection of $O_m$ with the slab
$|b\cdot x|\le a$, up to a linear isomorphism. This prism--slab
interpretation is Proposition 3.6 of Birkemeyer, Brose, Brandenburg and
Pr\"un~\cite{BBBP26}. Formula (*) also determines the first attainable
face count strictly above the minimum.

\begin{corollary}\label{cor:prism-second}
For $m\ge3$, the second smallest value of $s(Q)$ is $3^m+2D_m$, where
\[
 D_m=\begin{cases}
  3^{m-1}-2^m+1, & 3\le m\le5,\\
  6\cdot3^{m-3}, & m\ge6.
 \end{cases}
\]
For $3\le m\le5$, it occurs precisely when $a>0$, one coefficient has
$|b_i|>a$, and all the others have $|b_i|=a$. For $m\ge6$, it occurs
precisely when $a=0$ and exactly three coordinates of $b$ are nonzero.
\end{corollary}

\begin{proof}
In (*) fix $h\ge1$. Then $e+l=m-h$, and the positive defect decreases
strictly as $e$ increases. Its minimum $H(h)$ occurs at $e=m-h$.
For $1\le h<m$,
\[
 H(h+1)-H(h)=2^h3^{m-h-1}-2^{m-h}>0.
\]
Indeed, writing $r=m-h-1$, the inequality is $2^{h-1}3^r>2^r$.
Either $h\ge2$ or $r\ge1$. Hence the minimum for $a>0$ among sections of
strictly larger face count has $h=1$ and equals $3^{m-1}-2^m+1$.
An example is $a=1$, $b=(2,1,\ldots,1)$.

For $a=0$ write $J(k)=3^{m-k}(3^k-3\cdot2^k+3)$. For $3\le k<m$,
\[
 J(k+1)-J(k)=3^{m-k-1}(3\cdot2^k-6)>0 .
\]
Thus the minimum positive value is $J(3)=6\cdot3^{m-3}$, attained for
example at $b=(1,1,1,0,\ldots,0)$. The difference of the two candidate
minima is $T(m)=3^{m-2}-2^m+1$. It is negative at $m=3,4,5$ and positive at
$m=6$. The identity $T(m+1)=2T(m)+3^{m-2}-1$ proves it stays positive for
all $m\ge6$, giving both the assertion and its equality cases.
\end{proof}

\section{Equality in products}\label{sec:products}
We can detect equality in a product by checking for the positive-side
face in each triple using only the heights in the two factors.
For each weighted Hanner polytope take a cyclic decomposition from Theorem~\ref{thm:td}. Thus $\rho$
partitions the nonempty faces into triples, $\rho^3F=F$, with
$m_F=-M_{\rho F}$. Define the height vector of the marked face $F$ by
\[
         h(F)=(M_F,M_{\rho F},M_{\rho^2 F}).
\]
The inequality $m_F\le M_F$ shows that each pair of adjacent entries has nonnegative
sum, including the pair at the end and the beginning. Faces of $A\times B$ are pairs.
Using the diagonal rotation $(F,G)\mapsto(\rho_A F,\rho_B G)$, their height
vectors for $u+v$ are $h_A(F)+h_B(G)$. All faces are marked in the test, so all relative
cyclic alignments occur.

\begin{theorem}\label{thm:test}
Let $A,B$ be Hanner polytopes of dimensions $a,b\ge1$ and let $(u,v)$ be a nonzero
product normal. For each pair of marked faces, let $z=h_A(F)+h_B(G)$.
Let $D$ be the number of pairs for which all three entries of $z$ are strictly positive,
or for which all three vanish. For $Q=(A\times B)\cap\ker(u+v)$,
\begin{equation}\label{eq:defect}
                  3s(Q)=3^{a+b}+2D .
\end{equation}
Consequently equality in the $3^{a+b-1}$ bound holds exactly when every pair passes the
test, meaning it has neither of these two height profiles.
\end{theorem}
\begin{proof}
In a triple with cyclic heights $(z_0,z_1,z_2)$, face $i$ is on the positive side exactly
when $z_i>0$ and $z_{i+1}\le0$. There is at most one such transition on a three-cycle.
If no transition occurs, a strictly positive entry forces all entries to be positive.
In the absence of a positive entry, the adjacent-sum inequalities force all entries to be zero.
Conversely either profile precludes such a transition. Hence a triple contains either one
positive-side face or none. Counting its three possible markings gives
$3p(A\times B,u+v)+D=3^{a+b}$. Lemma~\ref{lem:hemisphere} now yields
\eqref{eq:defect}.
\end{proof}

For a factor $K$ of dimension $d$ define its excess by
$e_K=s(K\cap\ker c)-3^{d-1}$, also using this expression when $c=0$. The same triple
count shows $3e_K=2D_K$ for the number of marked faces with one of the two failed profiles.
If two factor profiles both fail, their sum fails. Therefore $D_{A\times B}\ge D_A D_B$, and
\begin{equation}\label{eq:productexcess}
             2e_{A\times B}\ge 3 e_A e_B .
\end{equation}
At least one factor must attain its own minimum whenever the product attains equality.

\begin{corollary}\label{cor:interval}
Fix $u,v$ and let $r>0$. A pair of identically zero factor profiles rules out equality
for every $r$. If no pair of this kind occurs, the parameters giving equality for
$Q_r=(A\times B)\cap\ker(u+r v)$ form
\[
 (0,\infty)\setminus\bigcup_{F,G}J_{FG},
 \qquad
 J_{FG}=\{r>0:h_A(F)_i+r h_B(G)_i>0\ \text{for }i=0,1,2\}.
\]
Each $J_{FG}$ is an open interval, possibly empty or unbounded.
\end{corollary}
\begin{proof}
Positive rescaling multiplies each height of the second factor by $r$.
If $x_i+r y_i=0$ for every $i$, the nonnegative adjacent sums
$(x_i+x_{i+1})+r(y_i+y_{i+1})$ all vanish, forcing each adjacent sum in each vector
to vanish. A vector on an odd cycle with vanishing adjacent sums is zero. Thus the all-zero
obstruction is precisely the pair of zero factor vectors. The strictly positive obstruction
is the intersection of three open half-lines (allowing an empty or vacuous constraint).
For $y_i\ne0$ its boundary test is $r>-x_i/y_i$ if $y_i>0$, and $r<-x_i/y_i$ if $y_i<0$.
For $y_i=0$ the test is $x_i>0$. An endpoint of one interval is permissible unless it
belongs to a different forbidden interval.
\end{proof}

\subsection{Products of bipyramids}
Write $I=[-1,1]$. On the bipyramid $A\oplus I$, use the functional
$(x,t)\mapsto u(x)+U t$. Choose the sign of the apex coordinate so that $U>0$.
Call the apex dominant when $W_A=\max_A u\le U$. A centrally symmetric
factor also satisfies $W_A=\max_A |u|$.

\begin{theorem}\label{thm:bip}
Let $A,B$ be Hanner polytopes of dimensions $a,b\ge2$. Give $A\oplus I$ and $B\oplus I$
linear functionals with base restrictions $u,v$ and dominant apex coefficients
$U,V>0$, respectively. The central section of their product by the sum of these functionals
has $3^{a+b+1}$ nonempty faces if and only if $u=v=0$ on the bases and $U=V$.
In this case the section is linearly isomorphic to $(A\times B)\oplus I$.
\end{theorem}
\begin{proof}
Write $[F,\sigma]$ for the join of a base face with an apex. In the recursive
decomposition of Lemma~\ref{lem:sum}, a dominant segment contributes the special height vector
$(-U,U,U)$ and, for each nonempty proper face $F$ of $A$, the vector
\begin{equation}\label{eq:ordinary}
                  (U,M_F,-m_F)
\end{equation}
together with its cyclic rotations. Indeed the special orbit consists of the negative
apex, the whole body, and the positive apex. The ordinary orbit consists in order of
$[-F,+1]$, the equatorial face $F$, and $[-F,-1]$. Taking maxima gives \eqref{eq:ordinary}
since $U\ge W_A$. These faces exhaust the bipyramid, including ties at the dominant level.

In any polytope of dimension at least two with a nonzero centrally symmetric height range,
there is a proper face $F$ with $m_F\le0\le M_F$ and at least one strict inequality.
An edge path from a positive vertex to a negative vertex has a first edge from a positive
to a nonpositive vertex. This edge is proper. For a vanishing functional any proper face
satisfies the weak inequalities. Thus each factor has an ordinary vector with nonnegative
entries, one of them positive. A nonzero base functional supplies an ordinary vector
with at least two positive entries. If either base is active, rotate the vector of
the other factor so that a positive entry covers the only possible zero. All three sums
are then positive, which excludes equality by Theorem~\ref{thm:test}.

If $U>V$, pair a nonnegative ordinary vector of the first factor with the special vector
$(-V,V,V)$ so that $U$ meets $-V$. The three sums are positive. Interchanging factors
gives the same conclusion if $V>U$. Thus equality requires two zero bases and equal
apex heights. Conversely, in this case the only profiles are rotations of $(-U,U,U)$
and $(U,0,0)$. A direct check of their relative rotations gives neither a strictly positive
sum vector nor a zero sum vector. Theorem~\ref{thm:test} proves equality.

More explicitly, at height $s\in[-1,1]$ the first bipyramid has base slice
$(1-|s|)A$. This follows by taking the convex hull of the equatorial copy of $A$
and the two apices. The second bipyramid at height $-s$ has slice $(1-|s|)B$.
The linear map $((x,y),s)\mapsto((x,s),(y,-s))$ is injective, has image hyperplane
$t_1+t_2=0$, and maps $(A\times B)\oplus I$ onto the required section.
\end{proof}

\begin{corollary}\label{cor:cross}
Let $O_m=\conv\{\pm e_i:1\le i\le m\}$, and suppose $m,n\ge3$. For a nonzero normal
$(u,v)$ on $O_m\times O_n$, the section has $3^{m+n-1}$ nonempty faces exactly in the
following cases.
\begin{enumerate}
\item Both restrictions are nonzero, each is supported on a single coordinate, and the
absolute values of those two coefficients agree. The section is linearly isomorphic to
$(O_{m-1}\times O_{n-1})\oplus I$.
\item One restriction vanishes and the other has one or two nonzero coordinates. When
$u=0$, the section is linearly isomorphic to $O_m\times O_{n-1}$, and similarly when $v=0$.
\end{enumerate}
\end{corollary}
\begin{proof}
For two active factors choose a largest absolute coefficient in each, reflect its coordinate
if necessary, and use $O_m=O_{m-1}\oplus I$. The remaining coordinates give a base of
dimension at least two, with maximum at most the chosen coefficient. Theorem~\ref{thm:bip}
applies.

If $u=0$, the section is the product of $O_m$ with $O_n\cap\ker v$. Let
$k=\card{\{i:v_i\ne0\}}\ge1$. Proper nonempty faces of $O_n$ are signed vertex selections
containing no opposite pair. A positive-side selection uses at least one positive vertex
from the $k$ active axes, none of their negative vertices, and any consistent selection from
the $n-k$ zero axes. Thus $p=(2^k-1)3^{n-k}$. By Lemma~\ref{lem:hemisphere}, the difference
between $s(O_n\cap\ker v)$ and $3^{n-1}$ is
$2\bigl(3^{n-1}-(2^k-1)3^{n-k}\bigr)$. It vanishes for $k=1,2$. For $k\ge3$,
$3^{k-1}>2^k-1$, starting at $k=3$ and continuing by induction. Eliminating the only active
coordinate when $k=1$, or eliminating one and rescaling the other when $k=2$, identifies
the section with $O_{n-1}$. The equality case for zonotopes \cite[Remark~5]{SW25} gives another proof of the
one-factor criterion by polarity.
\end{proof}

\subsection{Two sets of equality parameters}
The set of minimizing scales can have two components or can consist of a single point.
\begin{example}[A four-cube]
Take two squares with coefficient pair $(2,1)$ on each and use the product normal
$(2,1,2r,r)$, $r>0$. The cube equality classification in the accompanying cube-equality supplement
gives two possibilities: a coefficient has magnitude at least the sum of the others,
or exactly four nonzero coefficients have the same magnitude. The second possibility
is excluded by the first two entries. In the first possibility either
$2\ge1+3r$ or $2r\ge3+r$. Thus the equality set is
$(0,1/3]\cup[3,\infty)$, and at both endpoints the section still has $27$ nonempty faces.
The cube classification is an input to this example. Its weight-partition antecedent
appears in Baltic Way 2018~\cite{Baltic18}.
\end{example}

\begin{example}[Two octahedra]
Take $O_3\times O_3$ with the first coordinate functional on each factor and scale the
second by $r>0$. Corollary~\ref{cor:cross} gives exactly the singleton $\{1\}$ as the equality
set. At that scale the five-dimensional section is $(O_2\times O_2)\oplus I$ and has
$243$ nonempty faces. Every other positive scale gives exactly $259$.
To see the latter count, the possible face ranges on either factor and their
multiplicities are
\[
\begin{array}{c|rrrrrr}
\text{range}&[-1,-1]&[-1,0]&[-1,1]&[0,0]&[0,1]&[1,1]\\
\hline
\text{multiplicity}&1&8&1&8&8&1 .
\end{array}
\]
Pair these intervals using \eqref{eq:prod}. For $0<r<1$, the contributions to
$p(O_3\times O_3,u+r v)$ from the six first-factor ranges, in the displayed order,
are $0,0,0,72,136,27$. They sum to $235$, so Lemma~\ref{lem:hemisphere} gives
$3^6-2\cdot235=259$. Interchanging factors and dividing the functional by $r$ gives
the count for $r>1$. At $r=1$ the same six contributions are $0,8,1,72,136,26$,
which sum to $243$ and give $3^6-2\cdot243=243$.
\end{example}

\section{Remarks}\label{sec:remarks}

\begin{remark}[The cube and biased intersecting families]
Let $K=[-1,1]^n$ and $c(x)=\sum_i w_i x_i$ with $w_i>0$. Assume that
$w(A)\ne w([n]\setminus A)$ for all $A\subseteq[n]$, where
$w(A)=\sum_{i\in A}w_i$. A face fixing exactly the coordinates of $A$ to
$+1$ has minimum height $w(A)-w([n]\setminus A)$. Thus the positive-side
faces are the ones with $A$ in the intersecting family
$\mathcal U=\{A:w(A)>w([n]\setminus A)\}$. There are $2^{n-|A|}$ choices
for the other coordinates, which are fixed to $-1$ or free. The number
of positive-side faces is $3^n\mu_{1/3}(\mathcal U)$, where $\mu_p$ is
the $p$-biased product measure on subsets of $[n]$.
Lemma~\ref{lem:hemisphere} identifies the cube-section bound under
this hypothesis with $\mu_{1/3}(\mathcal U)\le 1/3$. This bound holds
for every intersecting family. To see it, colour the coordinates
independently and uniformly with three colours. At most one colour
class belongs to $\mathcal U$, and each class has distribution
$\mu_{1/3}$. For the general biased problem see
\cite{FFFLO86,Friedgut08}. Brandenburg and Meroni~\cite{BM25} relate
generic cube sections to self-dual threshold functions and classify
their combinatorial types for $n\le7$. See \cite{BBBP26} for
reconstruction questions based on face counts of sections.

The cube-section bound with arbitrary normals also gives the
$3^d$ bound for centrally symmetric $d$-polytopes with at most $2d+2$
facets or vertices, by a slab representation and polarity. In
dimension five this is the application made in \cite{Kitamura26}.
\end{remark}

\begin{remark}[Which polytopes are covered]
Lemmas~\ref{lem:count}, \ref{lem:product} and~\ref{lem:sum} do not use that the factors are Hanner
polytopes: the class of centrally symmetric polytopes that have a normalised triangle
decomposition for every functional is closed under products and free sums, and every member $K$
of this class satisfies $s(K\cap H)\ge s(K)/3$ for all central hyperplanes $H$.
\end{remark}

\begin{remark}[Cubes and cross-polytopes]\label{rem:coordinatewise}
For the cube with nonnegative weights, the decomposition produced by Lemma~\ref{lem:product}
consists of the orbits of the map that replaces, in every coordinate, the state ``fixed to $+1$''
by ``fixed to $-1$'', ``fixed to $-1$'' by ``free'' and ``free'' by ``fixed to $+1$''. This is the
rotation used in \cite{Kitamura26}. Label the faces of an arbitrary Hanner polytope built from $d$
segments by vectors in $\{+,-,0\}^d$, and call a map \emph{coordinatewise} if it applies one of
the two cyclic permutations of the three states in every coordinate. For cross-polytopes the
orbits of the map above do not satisfy \eqref{eq:td}, but in computer experiments with random
nonnegative weights in dimensions $3$, $4$ and $5$ every orbit contained a face meeting the
hyperplane in its relative interior; we have not proved this. For all other Hanner polytopes of
dimension at most $5$ (one expression for each shape of expression tree) and for each of the
$2^{d}$ coordinatewise maps, the same experiments produced nonnegative weights for which some
orbit contains no such face. The triples of case~(b) and of case~(d) in the proof of
Lemma~\ref{lem:sum} are the place where the construction stops being coordinatewise.
\end{remark}

\begin{remark}[Sections of higher codimension]
Every centrally symmetric polytope is a central section of a cube, so the analogue of
Theorem~\ref{thm:main} for sections of all codimensions is the full conjecture. For a section of
codimension two the range $[m(F),M(F)]$ is replaced by a planar convex set, and we do not know a
substitute for \eqref{eq:td}. One natural attempt fails: writing the faces of $[-1,1]^n$ as vectors
in $\mathbb{F}_3^{\,n}$, the cube case of Theorem~\ref{thm:main} produces a linear map
$\mathbb{F}_3^{\,n}\to\mathbb{F}_3^{\,n-1}$ that is onto on the set of faces of the section, but
for the bipyramid over the $3$-cube, written as a section of codimension two of the $6$-cube, an
exhaustive search shows that no linear map $\mathbb{F}_3^{\,6}\to\mathbb{F}_3^{\,4}$ is onto on
its $81$ faces.
\end{remark}

\begin{remark}[Numerical checks]
The construction in the proofs of Lemmas~\ref{lem:segment}--\ref{lem:sum} was implemented, and
condition \eqref{eq:td} was checked in exact rational arithmetic on $13\,760$ weighted Hanner
polytopes of dimension at most $7$ (all expression trees up to dimension $5$, random ones in
dimensions $6$ and $7$), including weights with zeros, ties and negative values. The description
of faces and ranges in Section~\ref{sec:prelim} was compared with face lattices computed from
coordinates in $988$ instances of dimension at most $5$, and the number of faces of the section
with a convex hull computation in $192$ instances. These checks are no part of the proof.
\end{remark}

\begin{remark}[A mixed section outside locally anti-blocking coordinates]
Let $O_3$ be the octahedron and $C_4$ the cube. The section of $O_3\times C_4$ by the
hyperplane $V$ with normal $(2,4,6,1,3,5,8)$ has face numbers
$(92,306,410,276,96,16,1)$ including the body. It is neither simple nor simplicial.
It has no linearly equivalent locally anti-blocking realization, as can be checked by
the following finite obstruction.

Locally anti-blocking coordinates would give a basis of $V$ for which every coordinate deletion
maps the section into itself \cite[Lemma~7]{SW25}. Write one such deletion as
$x\mapsto x-\ell(x)u$ with $\ell(u)=1$. If two signed inequalities tight at a vertex $v$
have opposite strict signs on $u$, feasibility of the image forces $\ell(v)=0$.
The eight pairs of defining slabs determine a sign pattern for $u$ up to reversal.
There are $3\,200$ patterns with a nonzero component in each factor. Two linear relations
among the slab normals leave $1\,805$ candidates. For every remaining pattern the
vertices forced into $\ker\ell$ span $V$: the accompanying certificate checks rank six by
integer row reduction modulo $101$. Thus every deletion direction is supported in one factor.
The two pure subspaces of $V$ have dimensions two and three and cannot supply a basis of $V$.
The supplement gives the relations, two exact vertex enumerations, and the executable check.
This is an obstruction for the given realization and its linear images. Whether another
realization with the same face lattice is locally anti-blocking is a separate question.
\end{remark}

\section*{Formal verification and sources}

The accompanying Lean~4 development \cite{Lean4,mathlib} works with
the recursive realization of a Hanner polytope by a weighted tree.
At a leaf the functional is $x\mapsto wx$ on $[-1,1]$. At a product
or free-sum node it is the sum of the two restrictions. In
\texttt{Hanner.Tree.section\_faces\_exact} the number of nonempty
exposed faces of the realized section is the number of parent faces
with $m(F)<0<M(F)$ or $m(F)=M(F)=0$. The development also checks the
dimension of the section, transport under a given linear equivalence,
and reweighting to represent any linear functional on a fixed recursive
realization. The proof for abstract Hanner polytopes uses their defining
trees, and the projection corollary follows by polarity in the text.

The files in the archive check the product and rescaling criteria,
the bipyramid and cross-polytope equality cases, and the vertex-avoiding
free-sum inequality for the realized sections. For free sums with ties
and for prisms, they verify the counting identities and the indicated
numerical criteria. The geometric classification and sharpness arguments
are in the text. The cube companion verifies exact counts and equality
for cube sections. Its three-way weight partition has an earlier
source in Baltic Way 2018~\cite[Algebra, Problem~1]{Baltic18}.

The \href{https://doi.org/10.5281/zenodo.24647765}{second archive
release} contains the Lean~4.19.0 sources with Mathlib pinned to
\texttt{c44e0c8ee63c}, the declaration index, and the scripts for the
examples in Section~\ref{sec:remarks}. The verified declarations use
the standard axioms \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}.

\section*{Author contributions and use of AI}

Peiwei Wu and Qian Peng conceived the study, searched the literature,
developed and reviewed the mathematical arguments, and drafted the
manuscript. They used Anthropic Claude in developing the initial
cube and Hanner-section proofs, writing their Lean formalization,
and drafting the text.

The first release gives the section bound and studies when a cut
attains it for a free sum or a prism. OpenAI Codex helped derive
these refinements, audit the proofs and references, and write the
formal checks, including the certificate for the mixed section.
The second release addresses equality for products, where replacing
one restriction by a positive multiple can change the face count.
Codex helped derive the height-profile and rescaling tests and their
bipyramid and cross-polytope consequences. Its work also included the
geometric completeness argument, Lean development, computational
checks, and revisions to the exposition.

\end{document}